\documentclass[11pt]{amsart}
\usepackage[margin=1.1in]{geometry}
\usepackage{amsmath,amssymb,amsthm,booktabs}
\usepackage{tikz}
\usetikzlibrary{calc,arrows.meta,patterns,decorations.pathreplacing,positioning}
\usepackage[hidelinks]{hyperref}
\usepackage{xcolor}

\definecolor{ink}{HTML}{1F2A44}
\definecolor{hot}{HTML}{C0392B}
\definecolor{cool}{HTML}{2E86C1}
\definecolor{mid}{HTML}{95A5A6}
\definecolor{wash}{HTML}{FCF3CF}
\definecolor{route}{HTML}{E67E22}

\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\theoremstyle{definition}

\theoremstyle{remark}

\tikzset{
  dot/.style={circle, fill=ink, inner sep=1.4pt},
  rdot/.style={circle, fill=hot, inner sep=1.7pt},
  bdot/.style={circle, fill=cool, inner sep=1.7pt},
  vtx/.style={circle, draw=ink, fill=white, thick, inner sep=1.5pt},
  arr/.style={-{Stealth[length=2.3mm]}, ink, thick},
  darr/.style={{Stealth[length=2.3mm]}-{Stealth[length=2.3mm]}, ink, thick},
  red path/.style={hot, line width=1.6pt, line cap=round, line join=round},
  blue path/.style={cool, line width=1.6pt, line cap=round, line join=round},
  skel/.style={ink, line width=1.1pt},
  wmark/.style={route, line width=3.2pt, line cap=round},
  stage/.style={draw=ink, rounded corners=3pt, fill=wash, align=center, font=\small, inner sep=5pt,
    minimum height=1.3cm, text width=3.3cm},
  cell/.style={draw=ink, minimum size=0.42cm, inner sep=0pt, font=\scriptsize},
}
\newcommand{\wall}[2]{\fill[pattern=north east lines, pattern color=mid] (-0.55,#1) rectangle (-0.3,#2);
  \draw[mid, thick] (-0.3,#1) -- (-0.3,#2);}

\title[Wilf's identity]{A direct proof of Wilf's identity\\ for permutations without long increasing subsequences}
\author{Vamshi Jandhyala}
\date{18 December 2026}

\begin{document}

\begin{abstract}
Let $u_k(n)$ count permutations of $[n]$ with no increasing subsequence longer than $k$, and $y_k(r)$ the involutions
of $[r]$ with the same property. In 1992 Wilf proved that for every even $k$,
$\binom{2n}{n}u_k(n)=\sum_r(-1)^r\binom{2n}{r}y_k(r)\,y_k(2n-r)$, using determinants of Bessel functions, and asked
for a combinatorial proof. We give one: an explicit sign-reversing involution on pairs of involutions whose fixed
points are all positive and correspond bijectively to an $n$-element subset of $[2n]$ together with a pair of
standard Young tableaux of the same shape. The involutions become two teams of walkers next to a wall, and the
heart of the argument is a parity rule that forces all wall bounces on one closed curve to have the same colour.
\end{abstract}

\maketitle

\section{The identity}

An increasing subsequence of a permutation $\pi$ is a set of positions $i_1<\dots<i_\ell$ with
$\pi(i_1)<\dots<\pi(i_\ell)$. Fix $k$, and write
\begin{gather*}
  u_k(n)=\#\{\pi\in S_n:\ \text{no increasing subsequence of length }k+1\},\\
  y_k(r)=\#\{\pi\in S_r:\ \pi=\pi^{-1},\ \text{no increasing subsequence of length }k+1\}.
\end{gather*}
So $u_2(n)$ is the Catalan number and $y_2(r)=\binom{r}{\lfloor r/2\rfloor}$. Wilf~\cite{W} proved:

\begin{theorem}[Wilf, 1992]\label{thm:wilf}
For every even $k$ and every $n\ge1$,
\begin{equation}\label{eq:wilf}
  \binom{2n}{n}\,u_k(n)\;=\;\sum_{r=0}^{2n}(-1)^r\binom{2n}{r}\,y_k(r)\,y_k(2n-r).
\end{equation}
\end{theorem}

For $k=2$ and $n=3$ the right side is
\[
  20-60+180-180+180-60+20=100=\binom63\cdot5 ,
\]
a heavily cancelling sum with a clean answer. It is worth trying $k=2$, $n=2$ by hand ($6-12+24-12+6$) before
reading on. For odd $k$ the identity is false: with $k=1$, $n=1$ the left side is $2$ and the right side is $0$.

Wilf's proof compares determinants of Bessel functions. He asked for a combinatorial proof; Bóna~\cite{B09}
supplied one when $k\ge2n$ and found the right formula for odd $k$, and reported a bijective proof for $k=2$ by
R.~Smith and M.~Coleman; his book~\cite[Chapter~7, Problems Plus~12]{B22} still records the even
case as wanting ``a direct bijective proof, but none is known to this day''. Mishna's survey~\cite{M} asks for a
lattice-path interpretation; lattice walks were tied to these counts by Gessel~\cite{Ge} and by Gessel, Weinstein and
Wilf~\cite{GWW}. Grabiner~\cite{G95} proved the underlying determinant identity by reflecting walks in
Weyl chambers, with the involution principle supplying a bijection.

Here is a direct proof. The right side of \eqref{eq:wilf} counts triples $(S,p,q)$: a subset $S\subseteq[2n]$ with
$|S|=r$, an involution $p$ of $S$ and an involution $q$ of $[2n]\setminus S$, each with no long increasing
subsequence, with sign $(-1)^{|S|}$. We build a rule that pairs these triples off in pairs of opposite sign. The
triples left unpaired all have sign $+1$, and they correspond one-to-one with the objects on the left side.

The proof has four steps.
\begin{enumerate}
\item Each involution becomes a team of $k/2$ walkers moving beside a wall (Section~\ref{sec:enc}).
\item The two teams, red and blue, share the line. Ignoring colours, the sites holding exactly one walker trace closed
curves (Section~\ref{sec:curves}).
\item A parity rule shows that all wall bounces on one curve have the same colour, which yields the pairing
(Section~\ref{sec:inv}).
\item Unfolding the wall turns the unpaired objects into $k$ walkers on a line, and these are counted by the left
side (Sections~\ref{sec:unfold} and~\ref{sec:sort}).
\end{enumerate}
Figure~\ref{fig:overview} shows the whole route.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[node distance=0.55cm and 0.95cm]
  \node[stage] (a) {pairs of involutions\\ $(S,p,q)$, sign $(-1)^{|S|}$};
  \node[stage, right=of a] (b) {two teams of walkers\\ beside a wall};
  \node[stage, right=of b] (c) {closed curves of\\ singly occupied sites};
  \node[stage, below=1.0cm of c] (d) {pair off: recolour a\\ double bounce, or a\\ curve with odd marks};
  \node[stage, left=of d] (e) {fixed histories,\\ all of sign $+1$};
  \node[stage, left=of e] (f) {$2m$ walkers on $\mathbb Z$,\\ then $(A,P,Q)$};
  \draw[arr] (a) -- node[above, font=\scriptsize] {\S2} (b);
  \draw[arr] (b) -- node[above, font=\scriptsize] {\S3} (c);
  \draw[arr] (c) -- node[right, font=\scriptsize] {\S4} (d);
  \draw[arr] (d) -- node[above, font=\scriptsize] {\S4} (e);
  \draw[arr] (e) -- node[above, font=\scriptsize] {\S5, \S6} (f);
\end{tikzpicture}
\caption{The route of the proof. The right side of \eqref{eq:wilf} is the signed count in the top-left box; the
pairing cancels everything except the fixed histories, and these are counted by the left side.}
\label{fig:overview}
\end{figure}

\section{From involutions to walkers}\label{sec:enc}

It is convenient to bound \emph{decreasing} subsequences instead. Under the Robinson--Schensted correspondence
involutions correspond to standard Young tableaux~\cite[Theorem~7.11]{B22}, the length of the first row is the longest
increasing subsequence~\cite[Theorem~7.5]{B22}, and reversing a permutation transposes its insertion
tableau~\cite[Theorem~7.7]{B22}, so the number of rows is the longest decreasing subsequence. Hence transposing
tableaux shows that the number of involutions with no increasing subsequence longer than $k$ equals the number with
no decreasing subsequence longer than $k$. Write $k=2m$.

Draw an involution as arcs over its labels, one arc for each $2$-cycle, with fixed points left alone
(Figure~\ref{fig:enc}). A \emph{$p$-nesting} is a family of $p$ arcs each inside the next.

\begin{lemma}\label{lem:nest}
An involution has no decreasing subsequence of length $2m+1$ if and only if it has no $(m+1)$-nesting and no
$m$-nesting with a fixed point under its innermost arc.
\end{lemma}

\begin{proof}
Nested arcs $(a_1,b_1),\dots,(a_p,b_p)$, with $a_1<\dots<a_p<b_p<\dots<b_1$, give the decreasing values
$b_1,\dots,b_p,a_p,\dots,a_1$ at positions $a_1,\dots,a_p,b_p,\dots,b_1$; a fixed point under the innermost arc adds
one more. Conversely, in a decreasing subsequence the points above the diagonal of the permutation matrix are left
ends of mutually nested arcs, the points below are right ends of nested arcs, and at most one point lies on the
diagonal. Length $2m+1$ forces $m+1$ on one side, or $m$ on each side with a fixed point, which the $m$ upper arcs
surround.
\end{proof}

Now read the labels from the largest down, keeping track of the arcs that are \emph{open}: their right end has been
read, their left end not yet. Record their nesting structure as a tableau $T$: insert the left end of an arc when
its right end is read, and delete it when it is reached. (Deletion is legal because it is then the largest entry of
$T$.) This is the encoding of Chen, Deng, Du, Stanley and Yan~\cite{CDDSY}, with fixed points added. At every moment
$T$ is the insertion tableau of the word formed by the left ends of the open arcs, listed in decreasing order of
their right ends: inserting at a right end keeps this true, and at a left end $a$, which is the largest letter of the
word, removing $a$ from the word removes its cell from the insertion tableau, because larger letters never bump
smaller ones. An increasing subword of that word is exactly a nesting of open arcs, so Schensted's
theorem~\cite{S} says that the length of the first row of $T$ is the largest nesting among the open arcs,
so by Lemma~\ref{lem:nest} the transposed shape $\lambda$ of $T$ has at most $m$ rows throughout, and fewer than $m$
whenever a fixed point is read. Put $x_i=i+\lambda_{m-i}$ for $i=0,\dots,m-1$. These are $m$ walkers at sites
$0\le x_0<x_1<\dots<x_{m-1}$; opening or closing an arc moves one walker by one step, and a fixed point, which can
only occur when $x_0=0$, is recorded as a \emph{wall bounce}: the bottom walker tries to step to $-1$ and stays
at $0$.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=0.9cm,y=0.9cm]
  \foreach \i in {1,...,5} {\node[dot] (n\i) at (\i,0) {}; \node[below=2pt, font=\small] at (\i,0) {$\i$};}
  \draw[ink, thick] (n1) to[out=70,in=110] (n2);
  \draw[ink, thick] (n4) to[out=70,in=110] (n5);
  \node[font=\small] at (3,-0.9) {$p=(1\,2)(3)(4\,5)$};
  \begin{scope}[xshift=7.2cm]
    \wall{-0.2}{2.7}
    \foreach \t/\lab in {1/5,2/4,3/3,4/2,5/1} {\node[font=\scriptsize, mid] at (-1.0,0.5*\t-0.25) {read \lab};}
    \draw[mid, ->] (0,-0.35) -- (1.6,-0.35) node[right, font=\scriptsize] {site};
    \node[font=\scriptsize, mid] at (0,-0.6) {$0$}; \node[font=\scriptsize, mid] at (1,-0.6) {$1$};
    \draw[red path] (0,0) -- (1,0.5) -- (0,1.0) -- (0,1.5) -- (1,2.0) -- (0,2.5);
    \draw[route, line width=2.6pt] (-0.22,1.05) -- (-0.22,1.45);
    \foreach \t/\x in {0/0,1/1,2/0,3/0,4/1,5/0} {\node[rdot] at (\x,0.5*\t) {};}
    \node[font=\scriptsize, align=left, anchor=west] at (1.5,1.3) {right end read: step out\\left end read: step
      back\\fixed point: bounce (orange)};
  \end{scope}
\end{tikzpicture}
\caption{For $m=1$ (no decreasing subsequence longer than $2$) one walker records the number of open arcs. Reading
labels $5,4,3,2,1$: the arc $(4,5)$ opens and closes, the fixed point $3$ is a bounce off the wall (orange), then
the arc $(1,2)$. For larger $m$ the $m$ walkers record the shape of the nesting structure of the open arcs.}
\label{fig:enc}
\end{figure}

\begin{lemma}\label{lem:enc}
This is a bijection between involutions of an $r$-element set with no decreasing subsequence longer than $2m$ and
closed walks of length $r$ of $m$ walkers on $\{0,1,2,\dots\}$, starting and ending at $(0,1,\dots,m-1)$, in which
each step moves one walker by $\pm1$ keeping the order strict, or bounces the walker at $0$ off the wall.
\end{lemma}

\begin{proof}
Reading the steps in the opposite order, a deletion is undone by adding the current label at the indicated corner
and an insertion by reverse row insertion, which returns the left end of the arc; a bounce creates a fixed point.
By Lemma~\ref{lem:nest} the walker constraints are exactly the subsequence bound.
\end{proof}

Figure~\ref{fig:worked} runs the encoding for an involution of $[7]$ with $m=2$. The two arcs $(2,7)$ and
$(4,6)$ are nested, so the first row of $T$ reaches length $2=m$; when the fixed point $3$ is read only the crossing
arcs $(1,5)$ and $(2,7)$ are open, the first row has length $1<m$, and the lower walker stands at the wall and
bounces.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=1cm,y=1cm]
  \begin{scope}[x=0.6cm, yshift=-0.4cm]
    \foreach \i in {1,...,7} {\node[dot] (a\i) at (\i,0) {}; \node[below=2pt, font=\scriptsize] at (\i,0) {$\i$};}
    \draw[ink, thick] (a1) to[out=65,in=115] (a5);
    \draw[hot, thick] (a2) to[out=65,in=115] (a7);
    \draw[hot, thick] (a4) to[out=65,in=115] (a6);
    \node[font=\scriptsize, align=center] at (4,-1.1) {$p=(1\,5)(2\,7)(3)(4\,6)$\\ nested arcs in red};
  \end{scope}
  \foreach \t/\act in {0/{start},1/{read $7$: insert $2$},2/{read $6$: insert $4$},3/{read $5$: insert $1$},
      4/{read $4$: delete $4$},5/{read $3$: bounce},6/{read $2$: delete $2$},7/{read $1$: delete $1$}} {
    \node[font=\scriptsize, anchor=east] at (7.0,-\t) {\act};}
  \begin{scope}[xshift=7.25cm]
    \node[font=\scriptsize, mid] at (0.21,0) {$\varnothing$};
    \node[cell] at (0.21,-1) {2};
    \node[cell] at (0.21,-2) {2}; \node[cell] at (0.63,-2) {4};
    \node[cell] at (0.21,-2.79) {1}; \node[cell] at (0.63,-2.79) {4}; \node[cell] at (0.21,-3.21) {2};
    \node[cell] at (0.21,-3.79) {1}; \node[cell] at (0.21,-4.21) {2};
    \node[cell] at (0.21,-4.79) {1}; \node[cell] at (0.21,-5.21) {2};
    \node[cell] at (0.21,-6) {1};
    \node[font=\scriptsize, mid] at (0.21,-7) {$\varnothing$};
  \end{scope}
  \begin{scope}[xshift=9.4cm, x=0.7cm]
    \fill[pattern=north east lines, pattern color=mid] (-0.55,0.3) rectangle (-0.3,-7.3);
    \draw[mid, thick] (-0.3,0.3) -- (-0.3,-7.3);
    \foreach \x in {0,...,3} {\node[font=\scriptsize, mid] at (\x,0.6) {$\x$};}
    \foreach \t in {0,...,7} {\node[font=\scriptsize, mid] at (-1.05,-\t) {$\t$};}
    \node[font=\scriptsize, mid] at (-1.05,0.6) {$t$};
    \draw[red path] (0,0) -- (0,-1) -- (1,-2) -- (1,-3) -- (0,-4) -- (0,-5) -- (0,-6) -- (0,-7);
    \draw[red path] (1,0) -- (2,-1) -- (2,-2) -- (3,-3) -- (3,-4) -- (3,-5) -- (2,-6) -- (1,-7);
    \draw[wmark] (-0.25,-4.12) -- (-0.25,-4.88);
    \foreach \t/\x/\y in {0/0/1,1/0/2,2/1/2,3/1/3,4/0/3,5/0/3,6/0/2,7/0/1} {\node[rdot] at (\x,-\t) {};
      \node[rdot] at (\y,-\t) {};}
    \node[font=\scriptsize] at (1.5,1.05) {site};
  \end{scope}
\end{tikzpicture}
\caption{The encoding for $m=2$. Reading the labels downwards, a right end inserts its left end into $T$ by row
insertion and a left end deletes itself. Walker $x_i$ stands at $i+c_{m-i}(T)$, where $c_j(T)$ is the length of
column $j$ of $T$; adding a cell in column $j$ moves walker $x_{m-j}$ up one site. Each row shows the tableau
and the two walkers after $t$ labels have been read; the orange bar is the bounce at the fixed point $3$.}
\label{fig:worked}
\end{figure}

A triple $(S,p,q)$ thus becomes a \emph{history}: $p$ gives $m$ red walkers, $q$ gives $m$ blue walkers, and the
$2n$ steps are interleaved in the order of their labels. Walkers of the same colour never share a site; a red and
a blue walker may. Each colour returns to its start, so it makes an even number of ordinary steps, and therefore
\begin{equation}\label{eq:sign}
  (-1)^{|S|}=(-1)^{\#\text{red bounces}}.
\end{equation}

\section{Forgetting the colours: closed curves}\label{sec:curves}

Forget the colours and look only at how many walkers sit at each site: $0$, $1$ or $2$. Draw time upwards and
mark a point $(t,x)$ whenever site $x$ holds exactly one walker after $t$ steps. Join these points as follows. A
site holding one walker that is not involved in step $t$ is joined straight up to time $t+1$. A step moving a walker
from $x$ to the adjacent site $y$ adds one more edge, depending on the occupancies before the step
(Figure~\ref{fig:moves}):

\begin{center}
\begin{tabular}{cccc}
\toprule
before $(x,y)$ & what happens & edge & colours at its ends\\
\midrule
$(1,0)$ & a walker moves & $(t,x)$ to $(t{+}1,y)$ & same\\
$(2,1)$ & a walker leaves a pair, joins a single & $(t,y)$ to $(t{+}1,x)$ & same\\
$(1,1)$ & two singles merge into a pair & $(t,x)$ to $(t,y)$ & opposite\\
$(2,0)$ & a pair splits into two singles & $(t{+}1,x)$ to $(t{+}1,y)$ & opposite\\
\bottomrule
\end{tabular}
\end{center}

A bounce at a site holding one walker is a vertical edge on the wall: we call it a \emph{mark}. A bounce at a site
holding two walkers, one of each colour, involves no point; we call it a \emph{double bounce}.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=0.85cm,y=0.85cm]
  \foreach \c/\lab/\bx/\by/\ax/\ay/\sx/\sy/\ex/\ey in {
      0/{$(1,0)$}/{0}/{}/{}/{1}/0/0/1/1,
      1/{$(2,1)$}/{0,0}/{1}/{0}/{1,1}/1/0/0/1,
      2/{$(1,1)$}/{0}/{1}/{}/{1,1}/0/0/1/0,
      3/{$(2,0)$}/{0,0}/{}/{0}/{1}/0/1/1/1} {
    \begin{scope}[xshift=3.6*\c cm]
      \draw[mid] (-0.3,0) -- (1.3,0); \draw[mid] (-0.3,1) -- (1.3,1);
      \node[font=\scriptsize, mid] at (-0.65,0) {$t$}; \node[font=\scriptsize, mid] at (-0.65,1) {$t{+}1$};
      \node[font=\small] at (0.5,-0.65) {\lab};
    \end{scope}}
  \begin{scope}[xshift=0cm]
    \node[rdot] at (0,0) {}; \node[rdot] at (1,1) {};
    \draw[skel] (0,0) -- (1,1);
  \end{scope}
  \begin{scope}[xshift=3.6cm]
    \node[rdot] at (-0.12,0) {}; \node[bdot] at (0.12,0) {}; \node[bdot] at (1,0) {};
    \node[bdot] at (0,1) {}; \node[rdot] at (0.88,1) {}; \node[bdot] at (1.12,1) {};
    \draw[skel] (1,0) -- (0,1);
  \end{scope}
  \begin{scope}[xshift=7.2cm]
    \node[rdot] at (0,0) {}; \node[bdot] at (1,0) {};
    \node[rdot] at (0.88,1) {}; \node[bdot] at (1.12,1) {};
    \draw[skel] (0,0) .. controls (0.2,0.45) and (0.8,0.45) .. (1,0);
  \end{scope}
  \begin{scope}[xshift=10.8cm]
    \node[rdot] at (-0.12,0) {}; \node[bdot] at (0.12,0) {};
    \node[bdot] at (0,1) {}; \node[rdot] at (1,1) {};
    \draw[skel] (0,1) .. controls (0.2,0.55) and (0.8,0.55) .. (1,1);
  \end{scope}
\end{tikzpicture}
\caption{The four ordinary steps, here with a red walker moving from site $x=0$ to $y=1$. Black edges join the
singly occupied sites. Along a slanted edge the colour is kept; across an arch it flips.}
\label{fig:moves}
\end{figure}

At the start and the end every site holds one walker of each colour, so there are no points there. Every point has
exactly one edge going into the time slab before it and one going into the slab after it (arches count as lying in
the slab they bulge into). So the edges form disjoint closed curves. Two observations from the table will be used
constantly:
\begin{itemize}
\item along a slanted or vertical edge the colour is the same, and across an arch it is opposite;
\item consequently the colouring of each curve is determined by the colour at any one of its points, and recolouring
a whole curve (swapping red and blue along it) is again a legal history.
\end{itemize}

Figure~\ref{fig:hist} shows a history with $m=1$ and $n=3$, and its two curves.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=1.1cm,y=0.62cm]
  \begin{scope}
    \wall{-0.2}{6.2}
    \foreach \t in {0,...,6} {\node[font=\scriptsize, mid] at (-0.9,\t) {$\t$};}
    \draw[red path] (-0.08,0) -- (0.92,1) -- (0.92,2) -- (-0.08,3) -- (-0.08,4) -- (-0.08,5) -- (-0.08,6);
    \draw[blue path] (0.08,0) -- (0.08,1) -- (0.08,2) -- (0.08,3) -- (1.08,4) -- (1.08,5) -- (0.08,6);
    \draw[cool, line width=2.6pt] (-0.22,1.15) -- (-0.22,1.85);
    \draw[hot, line width=2.6pt] (-0.22,4.15) -- (-0.22,4.85);
    \node[font=\small] at (0.5,-1.0) {a history};
    \node[font=\scriptsize, align=center] at (0.5,-1.75) {sign $(-1)^3$};
  \end{scope}
  \begin{scope}[xshift=3.9cm]
    \wall{-0.2}{6.2}
    \draw[skel] (0,1) .. controls (0.25,0.45) and (0.75,0.45) .. (1,1);
    \draw[wmark] (0,1) -- (0,2);
    \draw[skel] (1,1) -- (1,2);
    \draw[skel] (0,2) .. controls (0.25,2.55) and (0.75,2.55) .. (1,2);
    \draw[skel] (0,4) .. controls (0.25,3.45) and (0.75,3.45) .. (1,4);
    \draw[wmark] (0,4) -- (0,5);
    \draw[skel] (1,4) -- (1,5);
    \draw[skel] (0,5) .. controls (0.25,5.55) and (0.75,5.55) .. (1,5);
    \foreach \t/\c/\d in {1/bdot/rdot,2/bdot/rdot,4/rdot/bdot,5/rdot/bdot} {\node[\c] at (0,\t) {}; \node[\d] at (1,\t) {};}
    \node[font=\small] at (0.5,-1.0) {its curves};
    \node[font=\scriptsize, align=center] at (0.5,-1.75) {one mark each};
  \end{scope}
  \draw[darr] (5.6,3) -- node[above, font=\small] {swap colours} node[below, font=\scriptsize] {on the lower curve} (7.4,3);
  \begin{scope}[xshift=9.0cm]
    \wall{-0.2}{6.2}
    \draw[skel] (0,1) .. controls (0.25,0.45) and (0.75,0.45) .. (1,1);
    \draw[wmark] (0,1) -- (0,2);
    \draw[skel] (1,1) -- (1,2);
    \draw[skel] (0,2) .. controls (0.25,2.55) and (0.75,2.55) .. (1,2);
    \draw[skel] (0,4) .. controls (0.25,3.45) and (0.75,3.45) .. (1,4);
    \draw[wmark] (0,4) -- (0,5);
    \draw[skel] (1,4) -- (1,5);
    \draw[skel] (0,5) .. controls (0.25,5.55) and (0.75,5.55) .. (1,5);
    \foreach \t/\c/\d in {1/rdot/bdot,2/rdot/bdot,4/rdot/bdot,5/rdot/bdot} {\node[\c] at (0,\t) {}; \node[\d] at (1,\t) {};}
    \node[font=\small] at (0.5,-1.0) {its partner};
    \node[font=\scriptsize, align=center] at (0.5,-1.75) {sign $(-1)^2$};
  \end{scope}
\end{tikzpicture}
\caption{Left: red steps $0\to1$, blue bounces, red steps back, then blue steps out and back while red bounces. Middle:
the singly occupied sites form two closed curves, each with one mark (orange) on the wall. Right: swapping the colours
on the first curve gives another legal history, with one fewer red step and the opposite sign.}
\label{fig:hist}
\end{figure}

\section{The parity rule and the involution}\label{sec:inv}

\begin{lemma}[Wall lemma]\label{lem:wall}
All marks on one curve have the same colour.
\end{lemma}

\begin{proof}
Give red the value $0$ and blue the value $1$. For a point $v=(t,x)$ let $N(v)$ be the number of singly occupied
sites to the left of $x$ at time $t$, and put
\[
  \varphi(v)=\operatorname{colour}(v)+N(v)\pmod 2 .
\]
We show that $\varphi$ takes the same value at the two ends of every edge. Along a vertical or slanted edge the
colour is unchanged, and $N$ changes by an even number: a step elsewhere either moves one single walker to an
adjacent site without passing $v$, or creates or removes two singles at adjacent sites, which lie on the same side of
$v$. Along an arch, the two ends sit at adjacent sites with nothing singly occupied between them, so their values of
$N$ differ by exactly $1$, while their colours are opposite. So $\varphi$ is constant on each curve. A mark sits at
the wall, where $N=0$, so its colour equals that constant.
\end{proof}

Figure~\ref{fig:phi} illustrates the rule. It is a discrete form of a fact about closed curves: a closed curve
lying to the right of a line runs along that line in only one direction.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=1.25cm,y=0.95cm]
  \wall{-0.4}{0.6}
  \foreach \x/\c/\n in {0/rdot/0,1/bdot/1,3/rdot/2,4/bdot/3,6/bdot/4,7/rdot/5} {\node[\c] at (\x,0) {}; \node[font=\scriptsize] at (\x,-0.45) {$N{=}\n$};}
  \node[rdot] at (1.88,0) {}; \node[bdot] at (2.12,0) {};
  \node[rdot] at (4.88,0) {}; \node[bdot] at (5.12,0) {};
  \foreach \x in {0,...,7} {\node[font=\scriptsize, mid] at (\x,0.75) {$\x$};}
  \draw[skel] (3,0) .. controls (3.2,0.4) and (3.8,0.4) .. (4,0);
  \node[font=\scriptsize, align=left, anchor=west] at (7.5,0.1) {pairs at $2$ and $5$;\\ singles at $3,4$ about to
    merge:\\ $N$ differs by $1$, colours differ};
\end{tikzpicture}
\caption{One moment in time. Each single walker is labelled with the number of single walkers to its left. When two
adjacent singles merge (or a pair splits into two), their values of $N$ differ by one and their colours differ, so
colour plus $N$ agrees at both ends of the arch.}
\label{fig:phi}
\end{figure}

\begin{theorem}\label{thm:inv}
The following rule is a sign-reversing involution on histories, and every history it fixes has sign $+1$.
\begin{enumerate}
\item[(A)] If there is a double bounce, recolour the earliest one.
\item[(B)] Otherwise, if some curve carries an odd number of marks, swap the colours along the curve that carries
the earliest mark among all such curves.
\item[(C)] Otherwise, do nothing.
\end{enumerate}
\end{theorem}

\begin{proof}
In (A) both colours sit at the wall, so the bounce may belong to either; the curves are untouched, the same bounce is
still the earliest, and the number of red bounces changes by one. In (B) the swapped history is legal by the
observations of Section~\ref{sec:curves}, and its curves, marks and double bounces are the same, so applying (B)
again swaps the same curve back. The number of red bounces changes by the number of marks on that curve, an odd
number, so by \eqref{eq:sign} the sign reverses. Finally, if neither (A) nor (B) applies, every curve has an even
number of marks, all of one colour by Lemma~\ref{lem:wall}; so the number of red bounces is even and the sign is $+1$.
\end{proof}

So the right side of \eqref{eq:wilf} counts the fixed histories. It remains to count those.

\section{Unfolding the wall}\label{sec:unfold}

Fold the integer line at the wall, identifying $x$ with $-x-1$, so that $0$ is paired with $-1$, $1$ with $-2$, and
so on. A fixed history unfolds to $2m$ walkers on the whole line: a site holding a pair carries one walker on each
side, and a site holding one walker must choose a side. Choose it along each curve: start from the colour at the
curve's earliest point (red means the right side, blue the left), keep the side along vertical and slanted edges, and
change it across arches \emph{and across marks}. Because every curve of a fixed history has an even number of marks,
this choice closes up consistently.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=1.0cm,y=0.75cm]
  \begin{scope}
    \wall{-0.2}{4.2}
    \foreach \t in {0,...,4} {\node[font=\scriptsize, mid] at (-0.9,\t) {$\t$};}
    \draw[red path] (-0.08,0) -- (0.92,1) -- (0.92,2) -- (0.92,3) -- (-0.08,4);
    \draw[blue path] (0.08,0) -- (0.08,4);
    \node[font=\small] at (0.5,-0.9) {fixed history};
    \draw[cool, line width=2.6pt] (-0.22,1.15) -- (-0.22,2.85);
  \end{scope}
  \begin{scope}[xshift=3.3cm]
    \wall{-0.2}{4.2}
    \draw[skel] (0,1) .. controls (0.25,0.45) and (0.75,0.45) .. (1,1);
    \draw[wmark] (0,1) -- (0,2); \draw[wmark] (0,2) -- (0,3);
    \draw[skel] (1,1) -- (1,3);
    \draw[skel] (0,3) .. controls (0.25,3.55) and (0.75,3.55) .. (1,3);
    \foreach \t in {1,2,3} {\node[bdot] at (0,\t) {}; \node[rdot] at (1,\t) {};}
    \node[font=\small] at (0.5,-0.9) {one curve, two marks};
  \end{scope}
  \draw[arr] (5.0,2) -- node[above, font=\small] {unfold} (6.2,2);
  \begin{scope}[xshift=8.4cm]
    \draw[mid, dashed] (-0.5,-0.2) -- (-0.5,4.2);
    \foreach \x in {-2,...,1} {\node[font=\scriptsize, mid] at (\x,-0.45) {$\x$};}
    \draw[ink, line width=1.6pt] (-1,0) -- (-1,1) -- (0,2) -- (-1,3) -- (-1,4);
    \draw[ink, line width=1.6pt] (0,0) -- (1,1) -- (1,2) -- (1,3) -- (0,4);
    \foreach \t/\a/\b in {0/-1/0,1/-1/1,2/0/1,3/-1/1,4/-1/0} {\node[dot] at (\a,\t) {}; \node[dot] at (\b,\t) {};}
    \node[font=\small] at (-0.5,-0.95) {two walkers on the line};
    \node[font=\scriptsize, align=center] at (-0.5,-1.6) {each mark is a crossing\\ between $-1$ and $0$};
  \end{scope}
\end{tikzpicture}
\caption{A fixed history with $m=1$, $n=2$ (left), its single curve carrying two marks (middle), and the unfolded
walk of two walkers on the whole line, starting and ending at $(-1,0)$ (right). The blue walker's two bounces become a
step from $-1$ to $0$ and back.}
\label{fig:unfold}
\end{figure}

Every step of the unfolded picture moves exactly one of the $2m$ walkers by one unit without collision: an
ordinary step moves a walker on its side; at a merge the two singles are on opposite sides, so the moving walker
lands on the free mirror site; a split is the reverse; a mark is a walker crossing between $-1$ and $0$; and a double
bounce, which would be a collision, has been excluded. The walkers start and end at $(-m,\dots,m-1)$.

\begin{proposition}\label{prop:unfold}
Unfolding is a bijection from fixed histories to closed walks of length $2n$ of $2m$ walkers on $\mathbb Z$ that
start and end at $(-m,\dots,m-1)$, each step moving one walker by $\pm1$ with no two walkers ever at the same site.
\end{proposition}

\begin{proof}
Fold such a walk. A crossing between $-1$ and $0$ happens only when one of those two sites is empty, so it folds to a
mark, never to a double bounce. The folded picture has the same curves; colouring each curve so that its earliest
point gets the colour of its side reverses the construction, and the side rule forces an even number of marks on
each curve.
\end{proof}

\section{Counting walkers on the line}\label{sec:sort}

It remains to see that the closed walks of Proposition~\ref{prop:unfold} number $\binom{2n}{n}u_k(n)$. Record the
positions $z_1<\dots<z_k$ of the walkers as the weakly decreasing sequence $a_i=z_{k+1-i}-(m-i)$, which starts and
ends at $(0,\dots,0)$. Each step adds $1$ to one entry (an up step $U$) or subtracts $1$ (a down step $D$), keeping
the sequence weakly decreasing; there are $n$ of each. Let $A\subseteq[2n]$ be the set of times of the up steps.

\begin{lemma}[Local swap]\label{lem:swap}
For weakly decreasing sequences $\alpha,\gamma$, the two-step paths $\alpha\to\beta\to\gamma$ of the form $DU$ are
in explicit bijection with those of the form $UD$.
\end{lemma}

\begin{proof}
If $\alpha\ne\gamma$, the path removes from row $i$ and adds to row $j\ne i$, and the only other order is
$\alpha\to\alpha+e_j\to\gamma$, and both orders are legal. Indeed, if $\alpha-e_i$ were not weakly decreasing
then $\alpha_i=\alpha_{i+1}$, and as $j\ne i$ we would get $\gamma_i=\alpha_i-1<\alpha_{i+1}\le\gamma_{i+1}$,
contradicting that $\gamma$ is weakly decreasing; if $\alpha+e_j$ were not, then $\alpha_{j-1}=\alpha_j$ and
$\gamma_{j-1}\le\alpha_{j-1}<\alpha_j+1=\gamma_j$. If $\alpha=\gamma$,
removing from row $i$ is legal exactly when $i$ is the last row or $\alpha_i>\alpha_{i+1}$, and adding to row $i+1$
(row $1$ if $i$ is the last row) is legal in exactly the same cases; send one to the other.
\end{proof}

\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=1.3cm,y=1.0cm]
  \node[vtx, label=below:{\small$\alpha$}] (al) at (0,0) {};
  \node[vtx, label=above:{\small$\gamma$}] (ga) at (0,2) {};
  \node[vtx, label=left:{\small$\alpha-e_i$}] (lo) at (-1,1) {};
  \node[vtx, label=right:{\small$\alpha+e_j$}] (hi) at (1,1) {};
  \draw[arr, cool] (al) -- node[below left, font=\scriptsize] {$D$} (lo);
  \draw[arr, cool] (lo) -- node[above left, font=\scriptsize] {$U$} (ga);
  \draw[arr, hot] (al) -- node[below right, font=\scriptsize] {$U$} (hi);
  \draw[arr, hot] (hi) -- node[above right, font=\scriptsize] {$D$} (ga);
  \node[font=\scriptsize, align=center] at (0,-0.9) {$\alpha\ne\gamma$: swap the order};
  \begin{scope}[xshift=6.4cm]
    \node[vtx, label=below:{\small$\alpha$}] (b0) at (0,0) {};
    \node[vtx, label=above:{\small$\alpha$}] (b2) at (0,2) {};
    \node[vtx, label=left:{\small$\alpha-e_i$}] (bl) at (-1,1) {};
    \node[vtx, label=right:{\small$\alpha+e_{i+1}$}] (br) at (1,1) {};
    \draw[arr, cool] (b0) -- node[below left, font=\scriptsize] {$D$} (bl);
    \draw[arr, cool] (bl) -- node[above left, font=\scriptsize] {$U$} (b2);
    \draw[arr, hot] (b0) -- node[below right, font=\scriptsize] {$U$} (br);
    \draw[arr, hot] (br) -- node[above right, font=\scriptsize] {$D$} (b2);
    \node[font=\scriptsize, align=center] at (0,-0.9) {$\alpha=\gamma$: remove from row $i$ $\leftrightarrow$ add to row $i+1$};
  \end{scope}
\end{tikzpicture}
\caption{The local swap. A down step followed by an up step (blue) is exchanged for an up step followed by a down step
(red) with the same ends. When the two ends differ there is only one other order; when they agree, removal from row
$i$ is matched with addition to row $i+1$, cyclically.}
\label{fig:swap}
\end{figure}

Using Lemma~\ref{lem:swap}, repeatedly turn the leftmost $DU$ into $UD$ until the word is $U^nD^n$. The sequence of
moves depends only on $A$, so it can be undone. The sorted path climbs from $0$ to a partition $\mu$ of $n$ with at
most $k$ rows, adding one cell at a time, and descends again; label the $j$-th cell added on the way up by $j$, and the
$j$-th cell removed on the way down by $n+1-j$. This gives two standard Young tableaux $P$ and $Q$ of shape $\mu$. So the closed walks
correspond to triples $(A,P,Q)$, of which there are $\binom{2n}{n}u_k(n)$ by the Robinson--Schensted correspondence.
Together with Theorem~\ref{thm:inv} and Proposition~\ref{prop:unfold}, this proves Theorem~\ref{thm:wilf}.
\qed

\section{Remarks}

\begin{enumerate}
\item The proof uses the evenness of $k$ in one place: the two teams of $m=k/2$ walkers, unfolded, become one team of
$2m=k$ walkers. For odd $k$ there is no such pairing, and the identity fails.
\item No Weyl-group reflection and no involution principle is used: the only cancellation is the single explicit
involution of Theorem~\ref{thm:inv}, and the fixed points are matched with the left side by explicit bijections.
\item The involution, the unfolding and the final bijection have been checked by computer on every history with
$k\le 8$ and $n$ up to $5$ (about $2.9$ million objects). The whole argument has also been verified in the Lean
proof assistant with Mathlib: row insertion and its inverse, Schensted's theorem for the first row, Lemmas~\ref{lem:nest}
and~\ref{lem:enc}, the wall lemma, the involution, the unfolding, the sorting, and the Robinson--Schensted count
identifying the closed walks with $\binom{2n}{n}u_k(n)$. The formal theorem states \eqref{eq:wilf} with $u_k(n)$ the
number of permutations of $[n]$ with no increasing subsequence longer than $k$, and $y_k(r)$ counting involutions
with no \emph{decreasing} subsequence longer than $k$; the one fact quoted rather than formalised is the equality of
the two involution counts recalled at the start of Section~\ref{sec:enc}.
\end{enumerate}

\section*{Acknowledgements and use of AI}
This work was carried out with AI systems, which originated much of the mathematics; we record exactly which.
OpenAI Codex proposed the route of the proof: the encoding of both involutions as folded walkers, the colour-switch
involution of Theorem~\ref{thm:inv}, the unfolding of Section~\ref{sec:unfold} and the sorting of
Section~\ref{sec:sort}; it also checked the written proof and refereed the paper. Claude Opus~5.5 (Anthropic) proved
the wall lemma (Lemma~\ref{lem:wall}) by the parity argument given here, wrote the independent computer checks, wrote
the paper and produced the Lean formalisation. The author takes responsibility for the content.

\end{document}